\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\ifdefined\pdfgentounicode
  \input{glyphtounicode}
\fi
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype,enumitem,booktabs}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The minimum number of stable placements on the 4 × 4 neighborhood grid},
  pdfauthor={Paul Halász, Sándor Zám},
  pdflang={en},
  pdfsubject={Enumeration and classification of stable placements on neighborhood grids},
  pdfkeywords={neighborhood grids, stable placements, permutations, exact enumeration, Lean 4}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newcommand{\smallgrid}[1]{\left(\begin{array}{@{}rrrr@{}}#1\end{array}\right)}
\newcommand{\code}[1]{\texttt{#1}}

\title{The minimum number of stable placements\\on the 4~\texttimes~4 neighborhood grid}
\author{Paul Halász, Sándor Zám}
\date{January 1, 2027}

\makeatletter
\renewcommand{\@maketitle}{%
  \begingroup
  \centering
  {\Huge\@title\par}
  \vspace{12pt}
  {\LARGE\@author\par}
  \vspace{6pt}
  {\normalsize\@date\par}
  \endgroup
  \vspace{6pt}}
\makeatother

\begin{document}
\maketitle

\begin{abstract}
\noindent
A neighborhood grid is a rectangular array of planar points, one per cell.
A placement is stable if $x$ increases to the right along each row and $y$
increases up each column. We prove that every set of sixteen points with no
coordinate ties admits at least seven stable placements on the $4\times4$ grid.
Of the $16!$ permutations of $y$-ranks in increasing $x$-order, exactly
$31\,952$ attain this minimum. They form $362$ classes under reflections,
interchange of coordinates and swaps of points consecutive in both orders.
This settles the $4\times4$ case of Open~5.12 of McDonough, Reitebuch and
Skrodzki. The proof, including the finite enumeration, is formalized in Lean 4.
\end{abstract}

\section{Introduction}

In a stable neighborhood grid, sorted rows and columns let us search
nearby cells for approximate nearest neighbors, as in particle and crowd
simulations~\cite[\S\,1]{mrs}. Our stable placements are the
\emph{stable states} of~\cite[\S\,2]{mrs}.

Assign sixteen points with no coordinate ties to four rows of four.
Sorting each row by increasing $x$ fixes the placement. How few assignments
can make $y$ increase up every column?

For squares of side $n\geq4$, Skrodzki, Reitebuch and Polthier
\cite[\S\,3.5, Open~1]{srp} asked for a minimizing input. See also the
EuroCG paper with Das~\cite[\S\,4.1]{srpd}. For $n=4$,
Skrodzki~\cite[p.~39]{thesis} credits Adrian Neumann with finding an
input with exactly seven stable placements.

McDonough, Reitebuch and Skrodzki~\cite[Theorem~3.1 and Proposition~5.5]{mrs}
proved a lower bound of two for the $4\times4$ grid. The smallest count
in their nonuniform search of about $7\%$ of the inputs was seven.
They asked for the minimum and a classification of all minimizers on each
grid where uniqueness is impossible~\cite[p.~59, Open~5.12]{mrs}.
We answer both questions for the $4\times4$ grid by a computer-assisted
proof in which Lean verifies all finite checks.

We use the planar model of \cite[\S\,2, Definitions~2.1 and~2.4]{mrs}, with
ranks starting at zero. Write $[n]=\{0,\ldots,n-1\}$ and let $N=wh$.
Label the $N$ points, with no ties in either coordinate, by
increasing first coordinate. Replacing second coordinates by their ranks gives a
permutation $\sigma$ of $[N]$. A placement is a bijection
$P:[w]\times[h]\to[N]$, where columns are numbered from the left and rows
from the bottom. It is \emph{stable} if
\[
 P(c,r)<P(c',r)\quad(c<c'),\qquad
 \sigma(P(c,r))<\sigma(P(c,r'))\quad(r<r').
\]
Let $S_{w,h}(\sigma)$ count the stable placements and put $S=S_{4,4}$.

On permutations of $[16]$, take the equivalence relation generated by the following moves.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,nosep]
\item Reverse the word $\sigma$, or replace each entry $y$ by $15-y$.
\item Replace $\sigma$ by $\sigma^{-1}$.
\item Interchange $\sigma(i)$ and $\sigma(i+1)$ when $|\sigma(i)-\sigma(i+1)|=1$.
\end{enumerate}

\begin{theorem}\label{thm}
The minimum of $S$ is seven. Exactly $31\,952$ permutations attain it,
and they form $362$ equivalence classes.
\end{theorem}

\section{The lower bound outside the equality set}\label{cover}

Let $E$ be the set of $31\,952$ permutations listed in \code{minimizers.csv}
and, for the Lean proof, in \code{MinTree.lean}. Section~\ref{equality}
shows that these are exactly the minimizers. Call $\sigma(i)$ the height of
label~$i$. We group inputs by the relative order of the heights of the
middle eight labels. Split the labels into intervals
$L=\{0,\ldots,3\}$, $M=\{4,\ldots,11\}$ and $R=\{12,\ldots,15\}$.
We adapt the splitting step of \cite[p.~52, Algorithm~1]{mrs} by fixing
one outer column at a time. Let $B$ consist of stable placements with
first column $L$, and $A$ of those with last column $R$ but first column
different from $L$. By disjointness,
\begin{equation}\label{families}
 S(\sigma)\geq |B|+|A|.
\end{equation}
In $B$ the first column is sorted by height and every comparison across
its right edge holds automatically. Deleting it gives a bijection with
stable placements of $M\cup R$ in three columns. Deleting the last column
in $A$ similarly leaves $L\cup M$, with the first column still forbidden
to be $L$. Thus $|B|$ depends only on the order on $M\cup R$, and $|A|$
only on the order on $L\cup M$.

\begin{lemma}\label{outside}
If $\sigma\notin E$, then $S(\sigma)\geq8$.
\end{lemma}

\begin{proof}
For $i\in M$ let $r_i$ be the rank of $\sigma(i)$ among the heights of the
labels in $M$.
Complementing the heights replaces $r_7+r_8$ by $14-(r_7+r_8)$, and
reversing the word interchanges $r_7$ and $r_8$. These reflections preserve
$S$ and $E$, as verified independently in Section~\ref{equality}. We may
therefore assume
\[
 r_7<r_8,\qquad r_7+r_8\leq7.
\]
There are $7+5+3+1$ choices for this pair and $6!$ orders for the remaining
labels, giving $11\,520$ patterns. The patterns need not be inequivalent.

To extend an order of $k$ heights by four points, index the new points by
increasing height. Let $p(j)$ be the horizontal rank of the $j$th new point
among the four, and let $g_j$ count the old points below it. The data
\[
 p\in\mathfrak S_4,\qquad 0\leq g_0\leq g_1\leq g_2\leq g_3\leq k
\]
determine the extension uniquely, since points in a common gap are inserted
in index order. There are $4!\binom{k+4}{4}$ extensions, hence $11\,880$
for $k=8$ and $43\,680$ for $k=12$.

For each middle pattern the \emph{certificate}, a collection of precomputed
data, gives a threshold $0\leq b\leq8$ and two lists of candidate
placements. For each extension by $R$ we seek
$b$ witnesses in $B$. For each extension by $L$ we seek $8-b$ in $A$.
In the latter test we reverse the horizontal order to insert $L$ on the
right. The forced column $R$ is now first and the last column cannot be $L$.

A witness lists columns from left to right, each from bottom to top.
New points are indexed by height within their group of four, as are points
of a forced column. Each counted word uses all sixteen symbols and meets
the column restrictions. The \emph{checker}, a program proved correct in
Lean, intersects the sets of extensions
satisfying the twelve horizontal and twelve vertical adjacent comparisons.
For instance, new point $j$ lies above old rank $v$ exactly when $g_j>v$.
Two new points are compared horizontally by $p$ and vertically by their
indices. For a fixed input the symbols identify distinct points, so
strictly increasing word codes prevent duplicate counts.

For each extension the checker counts valid words up to the target.
If both targets are met, \eqref{families} gives eight placements. The lists
need not be exhaustive. Each shortfall fixes a twelve-point order. The four
missing points are now leftmost, so we reverse this order to insert them
on the right. The certificate contains $6\,567$ refinements for $B$ and
$8\,894$ for $A$, or $15\,461$ with multiplicity. For all $43\,680$ extensions
of each such order, the checker verifies eight unrestricted witnesses or
membership in $E$ up to reflection. Lean checks that the normalized patterns
and both extension tables are exhaustive.
\end{proof}

\section{The equality cases}\label{equality}

Moves~\textup{(i)} and~\textup{(ii)} generate the square symmetries.
We also allow~\textup{(iii)}.

\begin{lemma}\label{moves}
Equivalent inputs have the same number of stable placements.
\end{lemma}

\begin{proof}
For~\textup{(i)} and~\textup{(iii)} see \cite[Lemmas~6.10 and~6.11]{mrs}.
The placements corresponding to reversal and complementation are
$15-P(3-c,r)$ and $P(c,3-r)$, respectively. For~\textup{(ii)} transpose
and relabel by height, giving $\sigma(P(r,c))$ \cite[Lemma~2.3]{mrs}.

For~\textup{(iii)} we give a variant of the bijection. Put $j=i+1$. If $i$
and $j$ lie in the same row, leave the placement unchanged. They lie in
different columns and no third height separates their heights. If they
lie in different rows, exchange their cells. This preserves the height
in each cell, and no third label separates $i$ and $j$. Thus stability
is preserved and the same rule reverses the operation.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm}]
Encode $\sigma$ by $\sum_{i=0}^{15}\sigma(i)16^i$. The binary search tree
for $E$ has $31\,952$ strictly ordered keys. The checker verifies that
each key encodes a permutation and that its two reflections belong to the
tree. This proves the closure used in Lemma~\ref{outside}.

Each key has a nonnegative depth. The keys at depth zero represent $362$
chosen inputs, the \emph{representatives}, listed in
\code{representatives.csv} and, for the Lean proof, in \code{repList}.
At positive depth the certificate gives a legal move
to a key of smaller depth. By Lemma~\ref{moves} it suffices to count
placements at the representatives.

For each representative the certificate gives seven distinct stable
placements. For the upper bound insert labels in increasing order.
Choose a nonfull row and fill its leftmost vacancy. Reject a choice if
the height violates a comparison with any occupied cell of that column.
Each stable placement determines a unique branch since the row choices
force the cells. The recursion bounds the number of complete branches by
seven at every representative.

Thus $S=7$ on $E$ and $S\geq8$ elsewhere by Lemma~\ref{outside}.
By Lemma~\ref{moves} every move path starting in $E$ stays in $E$. The
checker verifies that a class index on $E$ is constant along each move
and takes distinct values at the $362$ representatives. They therefore
lie in distinct classes, and descent shows that every class occurs.
\end{proof}

\begin{example}\label{ex:rep}
The first representative, in order of increasing first coordinate, is
\[
 (0,7,15,13,10,8,3,4,2,6,11,14,12,9,5,1).
\]
The entries below are horizontal ranks. The first column of the first
grid reads $0,6,1,2$ from the bottom, with heights $0,3,7,15$.
Reversing the input gives the normalized middle pattern $(7,6,3,0,2,1,4,5)$.
After reflection the last five grids contribute to $B$ and none to $A$.
Thus $b=5$ in \code{D27.lean} gives a shortfall of three for $A$.
\begin{center}
\setlength{\arraycolsep}{4pt}
$\smallgrid{2&3&10&11\\1&4&5&12\\6&7&9&13\\0&8&14&15}\qquad\smallgrid{2&3&11&12\\1&4&5&10\\6&7&9&13\\0&8&14&15}\qquad\smallgrid{2&10&11&12\\3&4&5&13\\1&7&9&14\\0&6&8&15}\qquad\smallgrid{2&10&11&12\\3&4&9&13\\1&5&6&14\\0&7&8&15}$\\[10pt]
$\smallgrid{2&10&11&12\\3&4&9&13\\1&5&7&14\\0&6&8&15}\qquad\smallgrid{2&3&11&12\\4&5&10&13\\1&7&9&14\\0&6&8&15}\qquad\smallgrid{2&4&11&12\\3&5&10&13\\1&7&9&14\\0&6&8&15}$
\end{center}
\end{example}

\newpage
\section{Rectangular grids}

When both sides have length at least four, the following bound strengthens
the planar nonuniqueness result of \cite[Proposition~5.6 and Corollary~5.7]{mrs}.

\begin{corollary}\label{tile}
For all positive integers $w,h$ and every input $\sigma$,
\[
 S_{w,h}(\sigma)\geq 7^{\lfloor w/4\rfloor\lfloor h/4\rfloor}.
\]
\end{corollary}

\begin{proof}
For a vertical cut with $a$ cells to its left, assign the $a$ smallest
horizontal ranks to that side and the rest to the right. Any pair of
stable placements of the two parts gives a stable placement of the grid,
since all comparisons across the cut hold. Restriction recovers the pair.
For horizontal cuts use height ranks instead.

Cut off strips of width four and divide each into squares of height four,
retaining the remainders. For the remainders use the sorting construction
of Malheiros and Walter~\cite[\S\,III, pp.~181--182]{mw} in its rectangular
form~\cite[Theorem~3.1]{mrs}, with coordinates interchanged.
Take consecutive blocks of horizontal ranks
as columns and sort each column by height. Each of the
$\lfloor w/4\rfloor\lfloor h/4\rfloor$ squares admits at least seven
independent choices by Theorem~\ref{thm}.
\end{proof}

\section{Formal verification}

We use \mbox{Mathlib v4.24.0} and \mbox{Lean 4.24.0}~\cite{mathlib,lean}.
The directory \code{anc/} contains the proofs, certificates and data.
The formalization includes the bijection between stable placements of
points and of their ranks. The file \code{Audit.lean} displays the statements,
listed here without namespaces.

\begin{center}\small
\begin{tabular}{@{}ll@{}}
\toprule
Statement & Lean declaration \\
\midrule
Passage to ranks & \code{coordinate\_ranks}, \code{seven\_for\_points} \\
Certificate sizes & \code{pattern\_count}, \code{refinement\_counts} \\
Lower bound and multiplicity & \code{open\_5\_12\_four\_by\_four} \\
Attainment and equality set & \code{attained}, \code{S\_eq\_seven\_iff\_mem} \\
Classification by moves & \code{S\_eq\_seven\_iff\_moves}, \code{same\_tag\_iff} \\
Number of classes & \code{number\_of\_classes} \\
Corollary~\ref{tile} & \code{open\_5\_12\_lower\_bound}, \code{coordinate\_lower\_bound} \\
\bottomrule
\end{tabular}
\end{center}

From a fresh extraction, run \code{python3 verify.py} in \code{anc/}.
The first build needs Python 3.9 or later, Git, \code{curl}, \code{tar},
Lean's toolchain manager and network access. Lean checks the certificates
using \code{decide +kernel}. The subsequent audit permits only propositional
extensionality, classical choice and quotient soundness.

The command \mbox{\code{python3 verify.py {-}{-}python-only}} checks the finite
result without Lean. It reconstructs the extensions and enumerates stable
placements at each representative in increasing order of height. These
checks use the same witness data. The Lean proofs do not use the scripts.

\paragraph{Equality cases.}
The file \code{minimizers.csv} lists the $31\,952$ minimizing permutations.
Columns \code{y0} through \code{y15} give their heights in horizontal order.
The column \code{representative\_id} indexes the $362$ rows of
\code{representatives.csv} from zero. Each row gives a representative
and its class size. The verifier checks both tables against the formal
data. To reproduce Example~\ref{ex:rep}, run \mbox{\code{python3 check\_classes.py {-}{-}example}}.

\newpage
\paragraph{Independent enumeration.}
For $U$ a union of the blocks $L,M,R$, let $T(U)$ count its stable
placements in four rows. Prescribing $L$ as the first column or $R$ as
the last gives
\[
 S(\sigma)\ge T(M\cup R)+T(L\cup M)-T(M),
\]
since the placements with both columns prescribed are counted twice.
The program \code{independent.py} tests all $40\,320$ middle orders
without using the certificates. For $26\,335\,436$ inputs the right-hand
side is less than eight. Applying the same test to $\sigma^{-1}$ leaves
$951\,740$. The program counts placements up to eight for each survivor
and computes the move classes of the minimizers before reading either
table. To compare the results, run \mbox{\code{python3 independent.py {-}{-}compare}}
in \code{anc/} with NumPy and Numba installed. This separate check is
outside the Lean proof.

The file \code{Restatement.lean} derives the claims of the abstract,
Theorem~\ref{thm}, Lemma~\ref{moves} and Corollary~\ref{tile} from the formalization
using explicit definitions of placements and moves.

\section*{Use of AI}

We used Claude Opus 5.6 to generate the initial proofs, Lean code and
certificates. We used GPT-6.3 Astra in Codex to extend and check the
formalization and draft most of the paper. The formal proofs were verified
by the Lean kernel. We make no claim of human verification.


\begin{thebibliography}{7}
\raggedright

\bibitem{mw}
M.~de Gomensoro Malheiros and M.~Walter,
Simple and efficient
approximate nearest neighbor search using spatial sorting, in \emph{28th
SIBGRAPI Conference on Graphics, Patterns and Images}, IEEE, 2015, 180--187.
\href{https://doi.org/10.1109/SIBGRAPI.2015.37}{\mbox{doi:10.1109/SIBGRAPI.2015.37}}.

\bibitem{mathlib}
The mathlib Community,
The Lean mathematical library, in \emph{Certified Programs and Proofs
(CPP 2020)}, ACM, 2020, 367--381.
\href{https://doi.org/10.1145/3372885.3373824}{\mbox{doi:10.1145/3372885.3373824}}.

\bibitem{mrs}
A.~McDonough, U.~Reitebuch and M.~Skrodzki,
Combinatorial and asymptotic
results on the neighborhood grid, \emph{Discrete Applied Mathematics}
\textbf{372} (2025), 48--64.
\href{https://doi.org/10.1016/j.dam.2025.03.028}{\mbox{doi:10.1016/j.dam.2025.03.028}}.

\bibitem{lean}
L.~de Moura and S.~Ullrich,
The Lean 4 theorem prover and programming language,
in \emph{Automated Deduction (CADE 28)}, LNCS \textbf{12699},
Springer, 2021, 625--635.
\href{https://doi.org/10.1007/978-3-030-79876-5_37}{\mbox{doi:10.1007/978-3-030-79876-5\_37}}.

\bibitem{thesis}
M.~Skrodzki,
\emph{Neighborhood Data
Structures, Manifold Properties, and Processing of Point Set Surfaces},
Ph.D. thesis, Freie Universit\"at Berlin, 2019.
\href{https://doi.org/10.17169/REFUBIUM-4023}{\mbox{doi:10.17169/REFUBIUM-4023}}.

\bibitem{srp}
M.~Skrodzki, U.~Reitebuch and K.~Polthier,
Combinatorial and asymptotical results on the neighborhood grid,
\href{https://arxiv.org/abs/1710.03435v1}{arXiv:1710.03435v1}, 2017.

\bibitem{srpd}
M.~Skrodzki, U.~Reitebuch, K.~Polthier and S.~Das,
\href{https://ms-math-computer.science/preprint/2018_SRPD_NeighborhoodGrid.pdf}{Combinatorial
and asymptotical results on the neighborhood grid data structure}, in
M.~Korman and W.~Mulzer (eds.), \emph{EuroCG 2018 Extended Abstracts},
2018, 30:1--30:6.

\end{thebibliography}
\end{document}